\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,tikz,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,pdftitle={Spectral gaps of Rubik's Cube walks: weighted half turns and the n x n x n cube},pdfauthor={Dmitri Poddubny}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\CC}{\mathcal{C}}
\newcommand{\NN}{\mathcal{N}}

\title[Spectral gaps of Rubik's Cube walks]{Spectral gaps of Rubik's Cube walks:\\ weighted half turns and the $n\times n\times n$ cube}
\author{Dmitri Poddubny}
\thanks{ORCID: \href{https://orcid.org/0009-0006-5416-1477}{0009-0006-5416-1477}}
\date{Preprint, January 2027}

\begin{document}

\begin{abstract}
How fast do random turns scramble a Rubik's Cube? We measure the speed by the spectral gap of the random walk and prove two results.
For the $3\times3\times3$ cube we find the gap exactly for every share $h$ of half turns among the moves. It is largest when about $21.7\%$ of the moves are half turns,
namely for $h^*=(\sqrt{97}-4)/27$, where it equals $(31-\sqrt{97})/162\approx0.1306$. The usual walk has $h=1/3$ and gap $1/9$.
For the $n\times n\times n$ cube, where at each step a random slice is turned by $90^\circ$, $180^\circ$ or $270^\circ$ with equal probability, we prove that the gap is at least $2/(63n)$ for every $n\ge2$. The order $1/n$ was known,
with the constant $1/2484$ in place of $2/63$. We also improve the upper bound for even $n$ and conjecture the exact gap of this walk for all $n$. The proofs are computer-assisted. Lean verifies both theorems from a list of numerical bounds for explicit matrices; the bounds themselves are proved by programs in floating-point arithmetic, with bounds for the rounding errors.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The walks}
Turn a random slice of a Rubik's Cube by a random angle, and repeat. How many moves does it take until the cube is well mixed? A standard first measure is the spectral gap: the
share that the slowest decaying mode of the walk loses in one move.

Let $n\ge2$. A \emph{slice} of the $n\times n\times n$ cube is a layer of $1\times n\times n$ small cubes. The cube is fixed in space, and for odd $n$ the three middle slices are never turned. So
\[
  N=6\lfloor n/2\rfloor,\qquad\text{that is}\quad N=3n\ (n\text{ even}),\quad N=3(n-1)\ (n\text{ odd}),
\]
slices move. Let $G_n$ be the group generated by their quarter turns, as a group of permutations of
the $6n^2$ stickers, which are regarded as distinct. Fix $0\le h<1$. One step of the walk chooses one of the $N$
slices uniformly, and then turns it by $180^\circ$ with probability $h$, and by $90^\circ$ or
$270^\circ$ with probability $(1-h)/2$ each. Let $P_h$ be the transition operator on $\ell^2(G_n)$.
It is self-adjoint, and we study
\[
  \gap_n(h)=1-\lambda_2(P_h),
\]
where $\lambda_2$ is the second largest eigenvalue. For $h=1/3$ the $3N$ moves are equally
likely; this is the usual walk. For $h=0$ only quarter turns are made; this walk is periodic (Remark~\ref{rem:abs}). (For $h=1$ the walk does not reach all of $G_n$.)

For $n=3$ and $h=1/3$ the gap is $1/9$. This was proved by Qu \cite{Qu26} and independently in
\cite{Pod27}. For general $n$, the question of how fast the gap closes was asked on MathOverflow
\cite{MO438553}. The repository \cite{LeanRepo} contains a proof, with a Lean formalization, that
\begin{equation}\label{eq:phal}
  \frac1{2484\,n}\le\gap_n(1/3)\le\frac2{3n}\quad(n\ge2),\qquad
  \gap_n(1/3)\le\frac{2}{9(n-1)}\quad(n\ge3\text{ odd}),
\end{equation}
so the order is $1/n$. For quarter turns only it proves $\gap_n(0)\ge1/(1656\,n)$; Theorem~\ref{thm:alln} improves this to $1/(42\,n)$.

\subsection{Results}
For the $3\times3\times3$ cube we find the gap for every $h$. Put
\begin{multline*}
F(x,h)=x^4+(2h-26)x^3+(-48h^2-24h+232)x^2\\
+(-120h^3+840h^2-40h-808)x-32h^4+1056h^3-3488h^2+864h+832 .
\end{multline*}
For real $h$ all roots of $F(\cdot,h)$ are real (Section~\ref{sec:two}). Let $x_{\max}(h)$ be the largest one, and $\gamma(h)=1-x_{\max}(h)/12$.

\begin{theorem}\label{thm:weights}
For $0\le h<1$,
\[
  \gap_3(h)=\min\Bigl\{\frac{1-h}6,\ \gamma(h)\Bigr\}.
\]
Put $h^*=(\sqrt{97}-4)/27=0.21662\ldots$ The minimum is $\gamma(h)$ for $h\le h^*$ and $(1-h)/6$ for
$h\ge h^*$. The gap is largest at $h=h^*$ and only there, with
$\gap_3(h^*)=(31-\sqrt{97})/162=0.13056\ldots$ For quarter turns only,
$\gap_3(0)=1-x_0/12=0.111656\ldots$, where $x_0$ is the largest root of $x^3-18x^2+88x-104$.
\end{theorem}

So, measured by the spectral gap, the best share of half turns is about $21.7\%$ and not one third,
and the gap is then larger than $1/9$ by the factor $1.175$ (Figure~\ref{fig:gap}).

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=13cm,y=36cm]
\draw[->] (0,0.06) -- (0.63,0.06) node[right] {$h$};
\draw[->] (0,0.06) -- (0,0.178);
\foreach \x in {0,0.1,0.2,0.3,0.4,0.5,0.6} \draw (\x,0.06) -- (\x,0.0575) node[below] {\small $\x$};
\foreach \y in {0.08,0.10,0.12,0.14,0.16} \draw (0,\y) -- (-0.007,\y) node[left] {\small $\y$};
\draw[gray,dashed] (0,0.166667) -- (0.2166,0.13056);
\draw[gray,dashed] plot coordinates {(0.2166,0.13056) (0.250,0.13325) (0.275,0.13522) (0.300,0.13715) (0.325,0.13902) (0.350,0.14084) (0.375,0.14259) (0.400,0.14426) (0.425,0.14585) (0.450,0.14731) (0.475,0.14863) (0.500,0.14975) (0.525,0.15060) (0.550,0.15106) (0.575,0.15096) (0.600,0.15005)};
\draw[very thick,blue!60!black] plot coordinates {(0.0000,0.11166) (0.0241,0.11387) (0.0481,0.11605) (0.0722,0.11821) (0.0963,0.12034) (0.1203,0.12244) (0.1444,0.12452) (0.1685,0.12656) (0.1926,0.12858) (0.2166,0.13056)} -- (0.6,0.066667);
\fill (0.2166,0.13056) circle (1.6pt);
\node[above] at (0.2166,0.1345) {\small $h^*$};
\fill (0.33333,0.11111) circle (1.6pt) node[above right] {\small usual walk, $h=\frac13$: gap $\frac19$};
\fill (0,0.11166) circle (1.6pt) node[below right] {\small quarter turns only};
\node[gray] at (0.16,0.1615) {\small one edge: $(1-h)/6$};
\node[gray] at (0.47,0.1585) {\small a corner and an edge: $\gamma(h)$};
\end{tikzpicture}
\caption{The spectral gap of the $3\times3\times3$ cube as a function of the share $h$ of half turns
(solid). It is the smaller of two curves, which belong to two simple functions on the cube.}\label{fig:gap}
\end{figure}

For all sizes we use the following normalization. For a slice $s$ with quarter turn $g_s$ let
\[
  E_s=\tfrac14(1+g_s+g_s^2+g_s^3),\qquad L=\sum_s(1-E_s),
\]
where $s$ runs over the $N$ slices and $g_s$ acts on functions by $(g_sf)(g)=f(gg_s)$, and let $m(n)$ be the smallest nonzero eigenvalue of $L$ on
$\ell^2(G_n)$. Since $(g_s+g_s^2+g_s^3)/3=(4E_s-1)/3$,
\begin{equation}\label{eq:norm}
  \gap_n(1/3)=\frac{4\,m(n)}{3N}.
\end{equation}
So the order $1/n$ of the gap means that $m(n)$ stays between two positive constants.

\begin{theorem}\label{thm:alln}
For every $n\ge2$ we have $m(n)\ge\frac1{14}$. Hence
\[
  \gap_n(1/3)\ge\frac{2}{21N}\ge\frac{2}{63\,n},
\]
and $\gap_n(h)\ge\dfrac{1+h}{14N}$ for $0\le h\le\frac13$, $\gap_n(h)\ge\dfrac{1-h}{7N}$ for
$\frac13\le h<1$.
\end{theorem}

\begin{proposition}\label{prop:upper}
\emph{(a)} For even $n\ge2$ we have $m(n)\le(5-\sqrt{13})/2$, that is,
\[
  \gap_n(1/3)\le\frac{2(5-\sqrt{13})}{9n}=\frac{0.3098\ldots}{n}.
\]

\emph{(b)} For odd $n\ge3$ and $0\le h<1$, $\gap_n(h)\le\dfrac{2}{n-1}\gap_3(h)$.
\end{proposition}

\begin{conjecture}\label{conj}
$m(n)=\frac12$ for every odd $n\ge3$ and $m(n)=(5-\sqrt{13})/2$ for every even $n\ge2$. Equivalently,
\[
  \gap_n(1/3)=\frac2{9(n-1)}\ (n\text{ odd}),\qquad
  \gap_n(1/3)=\frac{2(5-\sqrt{13})}{9n}\ (n\text{ even}).
\]
\end{conjecture}

Table~\ref{tab:bounds} compares these statements with what was known.

\begin{table}[h]
\centering
\begin{tabular}{lll}
\toprule
Walk & Known & Here\\
\midrule
$n=3$, $h=1/3$ & gap $=1/9$ \cite{Qu26,Pod27} & \\
$n=3$, $h\ge0.3325$ & gap $=(1-h)/6$ \cite{Long27b} & the same, independently\\
$n=3$, $h<0.3325$ & & exact value\\
every $n$, $h=1/3$, lower bound & $1/(2484\,n)$ \cite{LeanRepo} & $1/(31.5\,n)$\\
every $n$, $h=0$, lower bound & $1/(1656\,n)$ \cite{LeanRepo} & $1/(42\,n)$\\
$n$ even, $h=1/3$, upper bound & $0.667/n$ \cite{LeanRepo} & $0.310/n$\\
$n$ odd, $h=1/3$, upper bound & $0.222/(n-1)$ \cite{LeanRepo} & conjectured to be exact\\
\bottomrule
\end{tabular}
\medskip
\caption{Known and new results.}\label{tab:bounds}
\end{table}

\subsection{The ideas}\label{sec:ideas}
This section explains the results without formulas. It is not used later.

\emph{What the gap measures.} A function on the positions of the cube describes a pattern that one may try to recognize after scrambling. The functions split into
independent modes, and each mode is multiplied by its own constant factor at every move. All modes except the constant one die out, unless only quarter turns are made (Remark~\ref{rem:abs}). The spectral gap is the share lost per move by the most persistent mode with a positive factor.
To find the gap one must guess the most persistent pattern, which is easy, and prove that no other pattern is more persistent, which is hard: the group of the $3\times3\times3$ cube has more than $4\cdot10^{19}$ elements.

\emph{Why $21.7\%$.} Look at a single edge piece and note only along which two axes its two stickers point. A half turn never changes this. So for this pattern every half turn is
a wasted move, and the fewer half turns, the better. Now look at one corner piece and one edge piece together. There is a pattern of this pair that quarter turns alone erase slowly, and half turns help to erase it. With few
half turns the second pattern is the most persistent one, with many half turns it is the first one. At $h^*$ both die out equally fast, and this is the best compromise. Theorem~\ref{thm:weights}
says that among all patterns on the cube only these two matter.

\emph{Why large cubes mix more slowly.} A move turns one slice out of about $3n$. A given piece lies in at most three of these slices, so it has to wait for about $n$ moves until it is moved at all. So the gap cannot be larger than a constant divided by $n$.

\emph{Why it is not worse than that.} Here is the danger: there are about $n^2/4$ types of pieces, and a proof that loses a constant factor for every type, or for every new slice, would be worthless for large $n$. We avoid this by
looking at one type at a time. A pattern that is not constant must depend on some type of pieces in an essential way. We pick one such type and use only the slices that move it. These are slices of at most three depths,
however large the cube is. All other pieces could still interfere, because the same slices move them too. But many of them are only rotated in groups of four, and
such rotations can be averaged out. In this way six cases and a few finite computations cover all sizes $n$.

\emph{Why the constant is not sharp.} In each case we compare the slices of one depth with the slices of another one, and use only the worst case for each comparison. The worst cases do not occur together. We believe that the truth is as simple as for the
$3\times3\times3$ cube: the most persistent pattern depends on a single edge if $n$ is odd, and on the corners only if $n$ is even (Conjecture~\ref{conj}).

\subsection{What is proved by computer}
Theorem~\ref{thm:alln}, and our proof of Theorem~\ref{thm:weights} for $h\ge\frac13$, rest on the case $n=3$, $h=1/3$, which we use in the following form
\cite{Qu26,Pod27}.

\begin{theorem}\label{thm:input}
Let $Q=\frac16\sum_fE_f$, over the six faces $f$ of the $3\times3\times3$ cube. In every nontrivial
irreducible representation of $G_3$, $Q\le\frac{11}{12}$, that is, $\sum_f(1-E_f)\ge\frac12$.
\end{theorem}

For a self-adjoint operator $A$, $A\le c$ means that all its eigenvalues are at most $c$, and similarly for $<$.

The known proofs of Theorem~\ref{thm:input} are computer-assisted. For $h\ge1/3$, Theorem~\ref{thm:weights} follows from
Theorem~\ref{thm:input} in a few lines. For $h<1/3$ we need
bounds for the largest eigenvalues of $6{,}938$ further matrices, of order up to $1{,}505{,}280$, and of some small ones; they are described in Appendices~\ref{app:three} and~\ref{app:cert}. Theorem~\ref{thm:alln} needs, besides Theorem~\ref{thm:input},
only the small computations listed in Appendix~\ref{app:comp}.

\subsection{What is verified in Lean}\label{sec:lean}
We formalized the results in Lean~4 with Mathlib, on top of \cite{Pod27,LeanRepo}; for $h=1/3$ the gap is the one defined in \cite{LeanRepo}.
\begin{itemize}
\item Corollary~\ref{cor:transfer}, Proposition~\ref{prop:upper} and the upper bound in Theorem~\ref{thm:weights} are proved without any hypothesis.
\item Theorems~\ref{thm:weights} and~\ref{thm:alln} are proved under explicit hypotheses. Each of these is a bound for the eigenvalues, or an upper bound for multiplicities, of explicitly given finite matrices: the
certificates of Proposition~\ref{prop:cert}, the small matrices of Appendix~\ref{app:small} and Remark~\ref{rem:rigour}, and the computations of Table~\ref{tab:comp}. Theorem~\ref{thm:input} is not a hypothesis; it follows from the same certificates.
\item The lists of cases are part of the formal proof: Lean checks that no case is missing.
\end{itemize}
The formal proof of Theorem~\ref{thm:alln} uses weaker constants than ours in Lemmas~\ref{lem:kappa} and~\ref{lem:centre}, which still give $\frac1{14}$; the constants in Table~\ref{tab:cases} are not verified in Lean. The matrix bounds are not checked by Lean, and neither is the agreement of the matrices in the programs with those in the Lean files. They rest on the programs described in the appendices.

\subsection{Related work}
Hough \cite{Hough26} proved cutoff for the walk by quarter turns of all slices, $n\ge4$, at time of order
$n^2/\log n$. So for large $n$ the gap does not determine the mixing time: $1/\gap_n$ is only of order $n$. The longer time is forced by counting, since $\log|G_n|$ is of order $n^2$ and there are at most $9n$ moves. For $h=1/3$ the repository \cite{LeanRepo} proves that the mixing time to total variation distance $1/4$ lies between $n^2/\log n$ and $18000\,n^3$. It also finds the smallest eigenvalue of $P_h$ for $h=1/3$ and $h=0$ (see Remark~\ref{rem:abs} for all $h$) and proves, for the same two values of $h$, that $\gap_{2d+1}(h)\le\gap_{2d}(h)$ for $d\ge1$. For the $3\times3\times3$ cube with $h=1/3$, the mixing time to total variation distance $1/4$ is $27$ moves
according to Qu \cite{Qu26}; this is a statistical result, obtained by Monte Carlo estimates with confidence at least $1-10^{-13}$. The earlier estimate was at least
$26$ moves \cite{QRY24}. A question on MathOverflow \cite{MO346106} asks for this time also for quarter turns, a case which we do not treat here. Fernique \cite{Fernique25}
studies other ways to scramble the cube. 

On 2 January 2027, when this paper was almost finished, C.~D.~Long made several manuscripts on random turns public. One of them \cite{Long27b} derives from the bounds in \cite{Qu26} that, in our notation, $\gap_3(h)=(1-h)/6$ for $\frac{499}{1501}\le h<1$, and that for these $h$ no other symmetric law with the same share of half turns has a larger absolute gap. We had found this formula for $h\ge\frac13$ independently (Section~\ref{sec:three}). Smaller $h$, and with them the function $\gamma$ and the maximum at $h^*$, are not treated there. Another manuscript \cite{Long27a} proves cutoff for the walk by random turns of all $3n$ slices of the cube with ordinary colours, for every fixed share $0<h\le0.3568$ of half turns. The leading term of the mixing time as $n\to\infty$ is the same for all these $h$, so the gain at $h^*$ concerns the gap of the $3\times3\times3$ cube and not the mixing time of large cubes.
For $h<\frac{499}{1501}$ we found no earlier work on the gap of the $3\times3\times3$ cube beyond general bounds for
quarter turns in \cite{LeanRepo}.

\subsection*{Plan}
Section~\ref{sec:upper} contains the simple functions that give all upper bounds for the gap. Sections~\ref{sec:three} and~\ref{sec:n} explain the two proofs; the details are in the appendices.
Section~\ref{sec:conj} discusses the conjecture.

\section{Slow functions}\label{sec:upper}

\subsection{One slice}

\begin{lemma}\label{lem:slice}
Let $U$ be unitary with $U^4=1$, $E=\frac14(1+U+U^2+U^3)$ and $A_h=\frac{1-h}2(U+U^3)+hU^2$. Then
\begin{align*}
  A_h&\le -h+(1+h)E &&(0\le h\le\tfrac13),\\
  A_h&\le (2h-1)+2(1-h)E &&(\tfrac13\le h\le1).
\end{align*}
\end{lemma}
\begin{proof}
On the eigenspaces of $U$ for $1,\pm i,-1$ the operator $A_h$ equals $1$, $-h$, $2h-1$, and $E$ equals
$1,0,0$. The right side minus the left side is $0,\,0,\,1-3h$ in the first line and $0,\,3h-1,\,0$ in
the second.
\end{proof}

\begin{corollary}\label{cor:transfer}
$\gap_n(h)\ge(1+h)\,m(n)/N$ for $0\le h\le\frac13$ and $\gap_n(h)\ge2(1-h)\,m(n)/N$ for
$\frac13\le h<1$.
\end{corollary}
\begin{proof}
Average Lemma~\ref{lem:slice} over the slices: $1-P_h\ge\frac{1+h}N L$, respectively
$1-P_h\ge\frac{2(1-h)}NL$.
\end{proof}

\begin{remark}\label{rem:abs}
By the same computation all eigenvalues of $P_h$ are at least $\min(2h-1,-h)$. The value $2h-1$ occurs for every $n$: the sign of the
permutation of the corners, multiplied by the signs of the permutations of all orbits of wings (Section~\ref{sec:n}), changes at every quarter turn. So at $h=0$ the walk is
periodic and does not converge, although $\gap_n(0)>0$. For $n=3$ the absolute gap
$1-\max_{\lambda\ne1}|\lambda|$ equals $\min(2h,\gap_3(h))$ for $h\le1/3$; it agrees with $\gap_3(h)$ as soon as $h\ge0.0585$, in
particular near $h^*$.
\end{remark}

\subsection{Two functions on the $3\times3\times3$ cube}\label{sec:two}
\emph{One edge.} Each sticker of an edge piece points along one of the three axes, and the two axes
$(a,b)$ differ. A quarter turn of a face containing the piece changes exactly one of the two axes to
the third one; half turns and the other faces change nothing. So the pattern $(a,b)$ walks on a hexagon and moves to each neighbour with probability
$(1-h)/6$. The function $w_a-w_b$ with $w=(1,-1,0)$ is an eigenfunction with eigenvalue
\[
  1-\tfrac{1-h}{6}\,2\bigl(1-\cos\tfrac{2\pi}6\bigr)=1-\tfrac{1-h}6 .
\]

\emph{A corner and an edge.} Follow one corner sticker and one edge sticker: $24\cdot24=576$ states.
Let $G(h)$ be the largest eigenvalue of $P_h$ on the orthogonal complement of the constants in the space of functions of the state. This space is
invariant, so $\gap_3(h)\le1-G(h)$ for every $h$. The $24$ rotations of the whole cube act freely on the states and commute with
$P_h$. Splitting by their representations, we computed the characteristic polynomial of $12P_h$
exactly; $F(x,h)$ is one of its factors. As $P_h$ is symmetric for real $h$, all roots of $F(\cdot,h)$ are real. At $h=0$ we have $F(x,0)=(x-8)(x^3-18x^2+88x-104)$, and the cubic factor is negative at $8$, so its largest root is $x_{\max}(0)$.

\begin{lemma}\label{lem:G}
\emph{(a)} For $0\le h<h^*$ we have $\gamma(h)<(1-h)/6$, and for $h^*<h<1$, $\gamma(h)>(1-h)/6$.

\emph{(b)} For $0\le h\le\frac13$, $G(h)=\max\{1-\gamma(h),\,1-\frac{1-h}6\}$.

\emph{(c)} $G$ is convex on $[0,1]$, and its minimum is at $h^*$ only.
\end{lemma}

Part (a) comes from the exact identity $F(10+2h,h)=-16(h-1)(h+1)(27h^2+8h-3)$, whose quadratic factor has the positive root $h^*$. The proof is in Appendix~\ref{app:G}.

\subsection{Upper bounds for larger cubes}

\begin{proof}[Proof of Proposition~\ref{prop:upper}]
(a) Inner slices do not move corners. Consider functions
\[ f(g)=\varphi(g^{-1}S)\,\varepsilon(g), \]
where $S$ is a fixed set of four corner positions, $\varphi$ is a function on the $70$ such sets, and $\varepsilon$ is the sign of the permutation of the corners. Inner slices do not change $f$. An outer quarter turn permutes the corners of its face in a $4$-cycle and changes the sign. In this basis $4L$ is an integer matrix of order
$70$, and an exact computation shows that the kernel of $L^2-5L+3$ has dimension $2$. Since $x^2-5x+3$ is irreducible over $\Q$, its two roots $(5\pm\sqrt{13})/2$ have the same multiplicity, which is therefore $1$. So $(5-\sqrt{13})/2$ is a nonzero eigenvalue of $L$, and \eqref{eq:norm} with $N=3n$ gives the claim.

(b) Inner slices move neither corners nor middle edges. On functions of these, a step of the walk on the $n\times n\times n$ cube is a step of the $3\times3\times3$ walk with probability $6/N=2/(n-1)$ and does nothing otherwise.
\end{proof}

The bound in (a) holds for odd $n$ too, but there $\frac12$, which comes from one edge, is smaller.

\section{The $3\times3\times3$ cube: the proof in outline}\label{sec:three}

\subsection{The case $h\ge1/3$}
By Corollary~\ref{cor:transfer} with $N=6$ and $m(3)\ge\frac12$ (Theorem~\ref{thm:input}),
$\gap_3(h)\ge(1-h)/6$. The eigenfunction of one edge shows that this is an equality. With Lemma~\ref{lem:G}(a),
Theorem~\ref{thm:weights} holds for $h\ge\frac13$.

\subsection{The case $h<1/3$}
We have to show that $P_h\le G(h)$ on every nontrivial irreducible representation. There are three steps.

\emph{One bound for all $h$.} Put $T=0.888$. If $Q<T$ on a representation, then Lemma~\ref{lem:slice} gives
\[
  P_h\le-h+(1+h)T=0.888-0.112\,h ,
\]
and this is less than $G(h)$ for all $0\le h\le\frac13$ (Appendix~\ref{app:three}). So a single inequality, which does not involve $h$, settles a representation for all $h$ at once. The threshold is almost
the best possible: at $h=0$ the line is only $0.00034$ below $G$.

\emph{Three faces instead of six.} The representations of the whole cube are far too large. But $P_h$ is the average of eight operators, one for each corner of the cube, and each of them involves only the three faces at that corner. So it is enough to bound the walk on
three faces, which move $7$ corners and $9$ edges. This leaves $6{,}546$ cases, and the same inequality for the average over the three faces holds in all of them except $13$ small ones.

\emph{The exceptions.} The $13$ exceptional cases have dimension at most $441$. For five of them the bound $G(h)$ is checked directly. The other eight occur in $427$ representations of the whole cube. Most of these satisfy $Q<T$. A few are spaces of functions of one corner and one edge, where the bound holds by the definition of $G$. In the remaining $17$ one exceptional case exceeds the bound, but for each corner only on a subspace; the eight subspaces are mutually orthogonal, so the excess is divided by $8$.

The precise statements and the proof are in Appendix~\ref{app:three}, and the certificates in Appendix~\ref{app:cert}.

\section{The $n\times n\times n$ cube: the proof in outline}\label{sec:n}

\subsection{Pieces}
Give the outer slices depth $1$, the next ones depth $2$, and so on up to $\lfloor n/2\rfloor$; the middle
slice of an odd cube has depth $0$. There are six slices of each depth $d\ge1$. A sticker has \emph{type} $(i,j)$ if the two lines
of its face through it have depths $i$ and $j$. The orbits of $G_n$ on the pieces are (Figure~\ref{fig:face}): corners $(1,1)$; middle
edges $(1,0)$, for odd $n$; \emph{wings} $(1,a)$; and \emph{centres} $(a,a)$, $(a,b)$ and, for odd $n$, $(a,0)$. Here
$a\ne b$ are at least $2$. The stickers with two different depths $a,b\ge2$ form two orbits, which are mirror images of each other; we call them $(a,b)$ and $(b,a)$. Every orbit of wings or centres has $24$ pieces. A wing has two stickers, but they lie in different orbits of
stickers, so a wing cannot be flipped in place. The six face centres $(0,0)$ do not move.

\begin{figure}[h]
\centering
\begin{tikzpicture}[scale=0.62]
\definecolor{cc}{RGB}{70,100,150}\definecolor{ww}{RGB}{225,170,80}\definecolor{me}{RGB}{190,90,70}
\definecolor{xx}{RGB}{120,170,120}\definecolor{ob}{RGB}{200,215,200}\definecolor{tt}{RGB}{165,140,190}
\foreach \i/\di in {1/1,2/2,3/3,4/0,5/3,6/2,7/1}{
 \node at (\i+0.5,0.55) {\small $\di$};
 \node at (0.55,\i+0.5) {\small $\di$};
 \foreach \j/\dj in {1/1,2/2,3/3,4/0,5/3,6/2,7/1}{
  \pgfmathtruncatemacro{\s}{\di*10+\dj}
  \def\col{ob}
  \ifnum\s=11 \def\col{cc}\fi
  \ifnum\s=10 \def\col{me}\fi \ifnum\s=1 \def\col{me}\fi
  \ifnum\s=12 \def\col{ww}\fi \ifnum\s=21 \def\col{ww}\fi \ifnum\s=13 \def\col{ww}\fi \ifnum\s=31 \def\col{ww}\fi
  \ifnum\s=22 \def\col{xx}\fi \ifnum\s=33 \def\col{xx}\fi
  \ifnum\s=20 \def\col{tt}\fi \ifnum\s=2 \def\col{tt}\fi \ifnum\s=30 \def\col{tt}\fi \ifnum\s=3 \def\col{tt}\fi
  \ifnum\s=0 \def\col{white}\fi
  \draw[fill=\col] (\i,\j) rectangle ++(1,1);
 }}
\foreach \c/\t [count=\k] in {cc/{corners $(1,1)$},me/{middle edges $(1,0)$},ww/{wings $(1,a)$},xx/{centres $(a,a)$},ob/{centres $(a,b)$ and $(b,a)$},tt/{centres $(a,0)$}}{
 \draw[fill=\c] (9.3,8.1-\k) rectangle ++(0.6,0.6); \node[right] at (10,8.4-\k) {\small \t};}
\end{tikzpicture}
\caption{One face of the $7\times7\times7$ cube. Numbers are depths.}\label{fig:face}
\end{figure}

\subsection{The strategy}
Write $L=\sum_dL_d$, where $L_d\ge0$ is the sum over the six slices of depth $d$. Since $L_d\ge0$, we may drop any $L_d$ in a lower bound for $L$; we always keep at most three.

\emph{One depth.} The slices of a single depth act, up to rotations of centres, like the six faces of a $3\times3\times3$ cube. So Theorem~\ref{thm:input} applies, and it gives $L_d\ge\frac5{22}(1-\Pi_d)$ in most cases, where $\Pi_d$ is the projection onto
the vectors that do not change under the slices of depth $d$ (Lemma~\ref{lem:kappa}).

\emph{Two depths.} If a vector is almost invariant under the slices of depth $d$, it must be far from invariant under those of another depth $d'$. The quantity that matters is the largest cosine $\|\Pi_d\Pi_{d'}\|$ between the two spaces of invariant vectors. If it is at most $s$, then two lower bounds
for $L_d$ and $L_{d'}$ combine to a lower bound for the sum (Lemma~\ref{lem:two}).

\emph{The cosine.} An invariant vector for one depth does not change if the pieces of one orbit are permuted by a large group $\NN$. So we may average over $\NN$ the projection for the other depth. The average is a concrete operator on a representation of $S_{24}$,
and its norm can be bounded by a finite computation. For wings and for the centres $(a,a)$ this gives $s^2\le\frac58$ (Lemmas~\ref{lem:trans} and~\ref{lem:three4}).

\subsection{The six cases}
A nonconstant eigenfunction (a mode) depends essentially on at least one orbit of pieces. Table~\ref{tab:cases} lists the cases in the order in which they are treated; each one assumes that the previous ones do not apply. The smallest bound is $0.0738\ldots>\frac1{14}=0.0714\ldots$, which
proves Theorem~\ref{thm:alln}. The details are in Appendices~\ref{app:lemmas} and~\ref{app:cases}.

\begin{table}[h]
\centering
\begin{tabular}{clll}
\toprule
Case & The mode depends on & Depths used & Bound for $m(n)$\\
\midrule
A & corners, or middle edges but no wings & $1$ & $3/14=0.214\ldots$\\
B & wings $(1,a)$ and centres $(a,a)$ & $1,a$ & $0.0852\ldots$\\
C & wings $(1,a)$ & $1,a$ & $0.0738\ldots$\\
D & centres $(d,d)$ & $1,d$ & $0.0738\ldots$\\
E & centres $(a,b)$ & $1,a,b$ & $0.0754\ldots$\\
F & centres $(a,0)$ only & $1,a$ & $0.0986$\\
\bottomrule
\end{tabular}
\medskip
\caption{The six cases in the proof of Theorem~\ref{thm:alln}.}\label{tab:cases}
\end{table}

\section{The conjecture}\label{sec:conj}

Conjecture~\ref{conj} says that the simple functions of Section~\ref{sec:upper} are the slowest ones. For $n=3$ this is the theorem of \cite{Qu26,Pod27}. We looked for counterexamples with $n\le7$: we took $3{,}080$ invariant spaces of functions of a few pieces from one to three orbits, twisted by
characters of the slices, and estimated the smallest nonzero eigenvalue of $L$ on each by Lanczos iteration. No value below the conjectured one was found. In $54$ of these cases the iteration had not converged when it was stopped, at values of at least $1.64$.
Lanczos estimates are upper bounds for the smallest eigenvalue, so a search of this kind can refute the conjecture but not prove it.

The proof of Theorem~\ref{thm:alln} cannot give more than $m(n)\ge0.0739$ with the constants used here, so a proof of the conjecture needs another idea. But the strategy of Section~\ref{sec:n}, with slices of at most three depths, suggests that the conjecture for all $n$ reduces to finitely many groups, the largest coming from the $7\times7\times7$ cube
with visible rotations of the centres. We have not worked out such a reduction in full, and the representations involved are far too large for the certificates of Appendix~\ref{app:cert}.

\section*{Code}
The programs, their logs, the Lean files and instructions for repeating every step are available under the Apache License 2.0, and this text under CC~BY~4.0, at \url{https://github.com/dpodd/rubiks-cube-nxnxn-spectral-gap}, archived as \href{https://doi.org/10.5281/zenodo.25910735}{doi:10.5281/zenodo.25910735}.

\section*{Use of AI tools and acknowledgements}
This work was done with substantial help from AI models, and the author takes responsibility for its content. The proofs, the programs, the Lean formalization and the text of this paper were produced by Claude (Anthropic) working with the author. Two parts go back to programs that Astra~6.3 (OpenAI) wrote for \cite{Pod27}: the whole-cube program of Appendix~\ref{app:cert} is a version of one of them, adapted by Claude, and Claude developed the three-face program from another one. Separate
instances of Claude reviewed the proofs of Theorems~\ref{thm:weights} and~\ref{thm:alln} with their own code. Gemini Neon (Google) refereed an early draft without knowing its origin; it recommended a major revision but found no fatal error, recomputed the small computations with its own programs (the largest ones only approximately), and pointed out missing arguments, which have been added here. Given only the statement of the problem, Astra and Gemini Neon had earlier found
different proofs of weaker bounds, $\gap_n(1/3)\ge4/(225n)$ and $\gap_n(1/3)\ge1/(77.54\,n)$; we have not checked the computations behind the latter. No specialist has checked the proofs yet.

\appendix

\section{The $3\times3\times3$ cube for $h<1/3$: details}\label{app:three}

\subsection{Proof of Lemma~\ref{lem:G}}\label{app:G}
(a) Expanding $F$ at $x=10+2h=12(1-\frac{1-h}6)$ gives
\begin{multline*}
  F(10+2h+t,h)=t^4+2(7+5h)\,t^3+4(13+30h-3h^2)\,t^2\\
  +32(1+9h+6h^2-8h^3)\,t+16(1-h^2)(27h^2+8h-3) .
\end{multline*}
The positive root of $27h^2+8h-3$ is $h^*$. For $0\le h<h^*$ the value at $t=0$ is negative, so $F(\cdot,h)$ has a root above
$10+2h$. For $h^*<h<1$ all coefficients are positive, so there is no root with $t\ge0$. Also $F(12,h)=32(1-h)(h+1)^2(h+11)\ne0$ for $h<1$, so the eigenfunctions
of $P_h$ that belong to the roots of $F$ are not constant.

Convexity in (c): $P_h$ is affine in $h$, so $G(h)=\max_v\langle P_hv,v\rangle$, over unit vectors $v$, is a maximum of affine functions.

(b) The inequality $\ge$ is clear. On functions of the edge sticker alone, the largest nonconstant eigenvalue is exactly
$\frac56$ at $h=0$ and $\frac89$ at $h=\frac13$, so by convexity it is at most the chord $(5+h)/6$.
Let $\mathcal X$ be the orthogonal complement of these functions, of dimension $552$; it does not depend on $h$. The exact computation of Section~\ref{sec:two} shows that each root of $F(\cdot,h)$ occurs on $\mathcal X$ with multiplicity at least two.
Let $\lambda_1(h)\ge\lambda_2(h)\ge\dots$ be the eigenvalues of $P_h$ on $\mathcal X$. At $201$ equally spaced nodes of $[0,h^*]$ we computed them in double precision: $\lambda_1$ and $\lambda_2$ agree with $1-\gamma$, and
$\lambda_2-\lambda_3>0.0037$. On $\mathcal X$ we have $P_h=M_0+hM_1$ with $\|M_1\|<1.193$, so by Weyl's inequality $\lambda_2-\lambda_3$ changes by less than $0.0026$ between a node and the points nearest to it, and $\lambda_2>\lambda_3$ on all of $[0,h^*]$. The continuous function $1-\gamma(h)$ is an
eigenvalue of multiplicity at least two, and it equals $\lambda_2$ at $h=0$. It cannot pass to $\lambda_3$, so it equals $\lambda_2$ everywhere on $[0,h^*]$, and then also $\lambda_1$, because of its multiplicity. On $[h^*,\frac13]$ the function $\lambda_1$ is convex,
and its values at the ends are $G(h^*)=0.86943\ldots$ and $0.86672\ldots$, so it is at most $(5+h)/6$.

(c) By (b), the left derivative of $G$ at $h^*$ is that of $1-\gamma$, which is $-0.08167\ldots$, and the right derivative is $\frac16$. As $G$ is convex, $h^*$ is its only minimum.\qed

\subsection{Three faces}
Let $H_3=(\Z_3\wr S_8)\times(\Z_2\wr S_{12})\supset G_3$.
Irreducible representations of $H_3$ are labelled by $(\lambda_0|\lambda_1|\lambda_2)\otimes(\alpha|\beta)$. Here
the partitions have total size $8$ for the corners and $12$ for the edges; $\lambda_j$ belongs to the corners on which the twist acts by the character $\omega^j$, $\omega=e^{2\pi i/3}$, and $\beta$ to the edges on which the flip acts by $-1$; a dash denotes the empty partition \cite{JamesKerber81}.
Every irreducible representation of $G_3$ occurs
in the restriction of one of them, so it suffices to bound $P_h$ on these, the \emph{cube cases}.

Spectra do not change if we permute $\lambda_0,\lambda_1,\lambda_2$, exchange $\alpha$ and $\beta$, or transpose all five partitions at once. Indeed, cyclic shifts of the $\lambda_j$, the exchange and the transposition are twists by characters that are trivial on $G_3$, and the exchange of $\lambda_1$ and $\lambda_2$ is complex conjugation. These
$24$ operations act on the labels, and labels are given up to them. The $12$ characters of $H_3$ that are trivial on $G_3$ form one orbit, that of the trivial representation.

For a corner $c$ let $Q_c=\frac13\sum_{f\ni c}E_f$, and let $P_{h,c}$ be the walk on the three faces at
$c$. Each face has four corners, so
\begin{equation}\label{eq:eight}
  Q=\tfrac18\sum_cQ_c,\qquad P_h=\tfrac18\sum_cP_{h,c}.
\end{equation}
Rotations of the whole cube lie in $H_3$, so the largest eigenvalue of $P_{h,c}$ on a representation of $H_3$ does not depend on
$c$. The three faces at $c$ move $7$ corners and $9$ edges. Hence the largest eigenvalue of $P_h$ on $V$ is at most the maximum of the largest
eigenvalues of $P_{h,c}$ on the irreducible constituents of $V$ restricted to
$(\Z_3\wr S_7)\times(\Z_2\wr S_9)$. There are $6{,}546$ such \emph{three-face cases}. The restriction removes one box from the corner label and three boxes, one at a time, from the edge label.

\begin{proposition}[computer-assisted]\label{prop:cert}
Let $T=0.888$.
\begin{enumerate}
\item[(i)] $Q_c<T$ for all three-face cases except possibly the $13$ of Table~\ref{tab:exc}.
\item[(ii)] There are $355$ cube cases containing an exception of type I. In $350$ of them $Q<T$. The other
five are the trivial one and $(8|-|-)(11|1)$, $(7,1|-|-)(11|1)$, $(7|1|-)(11,1|-)$, $(7|1|-)(11|1)$, of dimensions $12,84,88,96$.
\item[(iii)] There are $72$ further cube cases containing an exception of type III. In $55$ of them $Q<T$. The other
$17$ are those with corner label $(6,1|1|-)$.
\end{enumerate}
\end{proposition}

\begin{table}[h]
\centering
\begin{tabular}{cll}
\toprule
Type & Case (dimension) & Treatment\\
\midrule
I & $(7|-|-)(9|-)$ (1), $(7|-|-)(8|1)$ (9), $(7|-|-)(7|1,1)$ (36), & cube cases, \\
  & $(6,1|-|-)(8|1)$ (54), $(6|1|-)(8,1|-)$ (56), $(6|1|-)(8|1)$ (63) & Step 3\\
II & $(7|-|-)(6|3)$ (84), $(7|-|-)(5|4)$ (126), $(6|1|-)(7|1,1)$ (252), & $P_{h,c}\le\mu(h)<G(h)$\\
   & $(6|1|-)(7|2)$ (252), $(6|1|-)(7,1|1)$ (441) & \\
III & $A=(6,1|-|-)(7|1,1)$ (216), $B=(7|-|-)(7|2)$ (36) & cube cases, Step 4\\
\bottomrule
\end{tabular}
\medskip
\caption{The $13$ exceptional three-face cases.}\label{tab:exc}
\end{table}

\subsection{Small matrices}\label{app:small}
For the five cases of type II and for $A$ we need bounds for all $h\in[0,\frac13]$. At three values of $h$ we prove upper bounds for the largest eigenvalue of $P_{h,c}$ by Cholesky factorizations:
\begin{center}
\begin{tabular}{lccc}
\toprule
& $h=0$ & $h=\frac15$ & $h=\frac13$\\
\midrule
the five cases of type II & $0.8818$ & $0.8696$ & $0.8652$\\
$A$ & $0.8816$ & $0.8712$ & $0.8675$\\
\bottomrule
\end{tabular}
\end{center}
The order of the matrices is at most $441$, the smallest pivot is at least $2.1\cdot10^{-3}$, and the rounding error is below $10^{-9}$.
The largest eigenvalue is convex in $h$, so between two nodes it lies below the chord. Put
\[
\begin{aligned}
  \mu(h)&=0.888-0.088\,h, & \delta(h)&=0.008\,h &&(0\le h\le\tfrac15),\\
  \mu(h)&=0.8696-0.033\,(h-\tfrac15), & \delta(h)&=0.0016+0.00525\,(h-\tfrac15) &&(\tfrac15<h\le\tfrac13).
\end{aligned}
\]
Comparing the values at the nodes, we see that the chords for type II are at most $\mu$, those for $A$ are at most $\mu+\delta$, and $0.888-0.112\,h\le\mu(h)$. So on $[0,\frac13]$ we have $P_{h,c}\le\mu(h)$ on type II and $P_{h,c}\le\mu(h)+\delta(h)$ on $A$. Moreover,
\begin{equation}\label{eq:margins}
  \mu(h)+\tfrac18\delta(h)<G(h)\qquad(0\le h\le\tfrac13).
\end{equation}
To see this, let $z(h)$ be the left side. It is $0.888-0.087\,h$ on $[0,\frac15]$ and $0.8698-0.03234375\,(h-\frac15)$ on $(\frac15,\frac13]$. For $h\ge0.21663$ we have $z(h)<(5+h)/6\le G(h)$, because this holds at $0.21663$, $z$ decreases and $(5+h)/6$ increases.
For $h\le0.21663$ we have $F(12z(h),h)<0$; on each of the two intervals this is an inequality for a polynomial of degree $4$ in $h$, which has no zero there by an exact root count. As $F(x,h)\to\infty$ for $x\to\infty$, it gives $12z(h)<x_{\max}(h)$, that is, $z(h)<1-\gamma(h)\le G(h)$.
The smallest margin in \eqref{eq:margins} is $0.000026$, near $h=0.117$; at $h^*$, where $G(h^*)=0.86943\ldots$, it is $0.00017$. At $h^*$ the bound $\mu+\delta$ for $A$ exceeds $G$ by $0.0013$, so $A$ needs a separate argument (Step 4).

\subsection{Proof of Theorem~\ref{thm:weights} for $h<1/3$}
Let $0\le h\le\frac13$ and let $V$ be a nontrivial cube case. We show $P_h\le G(h)$ on $V$. With
Lemma~\ref{lem:G} this proves the theorem.

\emph{Step 1.} If $Q<T$ on a cube case, or $Q_c<T$ on a three-face case, then by Lemma~\ref{lem:slice}
$P_h$, respectively $P_{h,c}$, is at most $-h+(1+h)T=0.888-0.112\,h\le\mu(h)$.

\emph{Step 2.} If $V$ contains no exception of type I or III, then on every three-face constituent
$P_{h,c}\le\mu(h)<G(h)$, by Step 1 or by the bound for type II, and \eqref{eq:eight} gives the claim.

\emph{Step 3.} Let $V$ be one of the $355$ cases with an exception of type I. For $350$ of them Step 1 applies. The four
nontrivial others consist of functions of one corner sticker and one edge sticker, so
$P_h\le G(h)$ by definition.

\emph{Step 4.} Let $V$ be one of the $72$ further cases. For $55$ of them Step 1 applies. The other $17$ have corner label
$(6,1|1|-)$: exactly one corner carries a nontrivial twist character. Call it the coloured
corner. The three faces at $c$ do not move the opposite corner $c'$. Let $W_c\subset V$ be the subspace where the coloured corner is $c'$. On $W_c$ the corner label restricts to $(6,1|-|-)$, and on $W_c^\perp$ to
$(6|1|-)$ or $(5,1|1|-)$. So $B$, with corner label $(7|-|-)$, does not occur in $V$, and $A$ occurs only inside $W_c$. Exceptions of type I do not occur, since $V$ is not among the $355$ cases. So $P_{h,c}$, which preserves $W_c$, is at most
$\mu(h)+\delta(h)$ on $W_c$ and at most $\mu(h)$ on $W_c^\perp$. The eight subspaces $W_c$ are mutually orthogonal. By \eqref{eq:eight} and \eqref{eq:margins},
\[
  P_h\le\mu(h)+\tfrac18\delta(h)<G(h).\qed
\]

\begin{remark}\label{rem:rigour}
The proof of Lemma~\ref{lem:G}(b) uses eigenvalues computed in double precision, without bounds for the rounding errors. The theorem needs less: only that $P_h\le\max\{1-\gamma(h),1-\frac{1-h}6\}$ on the four cube cases of dimensions $12,84,88,96$ in Step 3. The Lean proof obtains this without those
eigenvalues. For the dimensions $12$ and $96$, where the bound is attained, it is proved exactly. For $84$ and $88$ the bounds $0.8712$ at $h=0$ and $0.8668$ at $h=\frac13$ have Cholesky certificates, and the chord between them lies below $G$ by at least $0.001$. The maximum is still unique, as in (c), because $1-\gap_3(h)=\lambda_2(P_h)$ is a maximum of affine functions.
\end{remark}

\begin{remark}
At $h=\frac13$ we have $P_h=\frac{4Q-1}3$ and $G=\frac89$, so the argument above gives $Q\le\frac{11}{12}$, which is Theorem~\ref{thm:input}. This theorem was not used in this appendix. So the certificates given here contain a proof of the gap $\frac19$.
\end{remark}

\section{The large certificates}\label{app:cert}

The bounds $Q_c<T$ and $Q<T$ in Proposition~\ref{prop:cert} are proved by the programs of \cite{Pod27}
with the threshold $11/12$ replaced by $T$ and the rounding analysis redone for the new constants. All representations are realized in Young's orthogonal form \cite{JamesKerber81}, where the quarter turns are products of sparse orthogonal matrices. All computations are in floating-point arithmetic with bounds for the rounding errors: double precision for the factorizations, single precision for the vectors $X_j$. Here we describe the inequalities that are checked.

\subsection{Three faces}
There are $6{,}533$ cases, of dimension up to $1{,}505{,}280$. Let $E_1,E_2,E_3$ be the projections for the three faces at $c$ and $S=3Q_c=E_1+E_2+E_3$. Suppose that $S$ has an eigenvalue $\lambda\ge3T=2.664$. The threefold rotation $\rho$ about $c$ satisfies $\rho E_i\rho^{-1}=E_{i+1}$ and commutes with $S$, so there is a unit vector $v$
with $Sv=\lambda v$ and $\rho v=\zeta v$, $|\zeta|=1$. Then all $\|E_iv\|^2$ are equal to $q=\lambda/3\ge T$.

\emph{Pair step.} Taking the inner product of $(E_1E_2+E_1E_3)v=(\lambda-1)E_1v$ with $E_1v$, and using $\langle E_3v,E_1v\rangle=\langle E_1v,E_2v\rangle$, we get $2\operatorname{Re}\langle E_2v,E_1v\rangle=(\lambda-1)q$. Since $\langle E_2v,E_1v\rangle=\langle E_2v,E_2E_1v\rangle$, the Cauchy--Schwarz inequality gives
\[
  \|E_2E_1v\|^2\ge\kappa_0\,q,\qquad \kappa_0=\Bigl(\frac{3T-1}2\Bigr)^2=0.692224 .
\]
Let the columns of $Y$ be an orthonormal basis of the image of $E_1$. The program finds a matrix $K$ with few columns such that
\begin{equation}\label{eq:pair}
  \alpha I-Y^*E_2Y+KK^*>0,\qquad \alpha=0.6879,
\end{equation}
and proves \eqref{eq:pair} by a Cholesky factorization. With $y=Y^*v$ this gives $\kappa_0q\le\|E_2Yy\|^2\le\alpha q+\|K^*y\|^2$. So the columns of $X_0=YK$, the \emph{probe vectors}, satisfy
\[
  \|v^*X_0\|^2\ge(\kappa_0-\alpha)\,T>0.0038 .
\]
The operators $E_1$ and $E_2$ lie in the group algebra of $(\Z_3\wr S_6)\times(\Z_2\wr S_7)$, so \eqref{eq:pair} has to be proved only once for each irreducible representation of this smaller group, up to symmetry.

\emph{Polynomial step.} For a fixed $0<r<1$ put $J=\frac{(1+r)^2}{3T}S-2r$ and
\[
  X_1=\tfrac12JX_0,\qquad X_j=JX_{j-1}-r^2X_{j-2}.
\]
Then $X_j=p_j(J)X_0$ with $p_j(x)=r^j\mathcal T_j(x/2r)$, where $\mathcal T_j$ is the Chebyshev polynomial. For $x\ge1+r^2$ we have $p_j(x)\ge\frac12$, while $|p_j(x)|\le r^j$ for $|x|\le2r$. On $v$ the operator $J$ takes a value $\ge1+r^2$. So $\|X_j\|_F\ge\|v^*X_j\|\ge\frac12\|v^*X_0\|$ for every $j$. The recurrence is run until the
computed norm contradicts this. If $D_j$ is the rounding error made in step $j$, the exact form of the inequality is
\[
  \|v^*X_0\|\le2\|X_k\|_F+\frac2{1-r^2}\sum_{j\le k}\|D_j\|_F ,
\]
and the program computes an upper bound for the right side. A case passes if its square is below $0.0037$. All $6{,}533$ cases pass.

\subsection{Whole cube}
There are $350+55=405$ cases, of dimension up to $258{,}720$. Small cases are treated by a Cholesky factorization of $T-Q$. For the others we use that opposite faces commute, so $(1-E_U)(1-E_D)\ge0$, that is $E_U+E_D\le1+E_UE_D$, and
\[
  6Q\le3+S',\qquad S'=E_UE_D+E_RE_L+E_FE_B .
\]
So it is enough to show $S'<6T-3=2.328$. Let $Y$ be an isometry onto the image of $E_UE_D$, and let $\rho$ be a rotation of the cube of order $3$ that permutes the axes. Then $S'=ZZ^*$ with $Z=[Y,\rho Y,\rho^2Y]$, and $Z^*Z$ is a block circulant matrix with blocks $I,C,C^*$, $C=Y^*\rho Y$. Hence
$S'<2.328$ is equivalent to
\[
  1.328\,I-\zeta C-\bar\zeta C^*>0\qquad(\zeta^3=1).
\]
These three Hermitian matrices have about one sixteenth of the order of $V$. Positive definiteness is proved by a Cholesky factorization of the matrix shifted by $2^{-9}$; all errors together are less than one fifth of the shift. Where this bound is not sharp enough, $T-Q$ is factored directly. All
$405$ cases pass.

\medskip
Floating-point estimates of eigenvalues were used only to choose the list of exceptions. The argument does
not depend on how that list was found, because every case outside it has a certificate.

\section{The $n\times n\times n$ cube: groups and lemmas}\label{app:lemmas}

\subsection{Representations}
Let $H_n=(\Z_3\wr S_8)\times(\Z_2\wr S_{12})\times\prod S_{24}$, with one factor $S_{24}$ for every orbit of
wings and centres; the factor $\Z_2\wr S_{12}$ is absent for even $n$. Since $G_n\subset H_n$, every irreducible representation of $G_n$ occurs in some $V=\bigotimes_oV_o$,
where $V_o$ is an irreducible representation of the factor of $H_n$ for the orbit $o$. It suffices to show that the nonzero eigenvalues of $L$ on every such $V$
are at least $\frac1{14}$. Let $\Gamma_d$ be the
group generated by the slices of depth $d$, and $\Pi_d$ the projection onto the $\Gamma_d$-invariant vectors. In general, $\Pi_K$ denotes the
projection onto the invariants of a group $K$. ``One-dimensional'', for a factor $S_{24}$, means trivial or sign.

If all $V_o$ are one-dimensional, each quarter turn acts on $V$ by $\pm1$, with the same sign for the six slices of one
depth. (Every slice has total twist and total flip zero.) Then $L=0$ or $L\ge6$. From now on some $V_o$ is not one-dimensional.

\subsection{Slices of one depth}
\emph{Depth 1.} The outer slices move corners and edges as in the $3\times3\times3$ cube: the wings
$(1,a)$ move like the $24$ stickers of the middle edges. All centres rotate within their faces, through the
same element of $\Z_4^6$. So $\Gamma_1$ is a quotient of the group of the $3\times3\times3$ cube with visible rotations of
the face centres, which is $\{(g,z)\in G_3\times\Z_4^6:\sgn g=(-1)^{\sum z_i}\}$, where $\sgn g$ is the common sign of the permutations of the corners and of the edges. In particular, $\Gamma_1$ contains the image of
the commutator subgroup $\CC\times\NN$ of $G_3$, which fixes all centres. Here $\CC$ consists of the even permutations of the corners
with total twist zero, and $\NN$ of the even permutations of the edges with total flip zero; $\NN$ acts on middle edges and on all orbits of wings at once. Also, $\Gamma_1$
contains the \emph{even part} $\{z\in\Z_4^6:\sum z_i\text{ even}\}$, which moves only centres.

\emph{Depth $a\ge2$.} The orbit $(a,a)$ moves like the stickers of the middle edges of the
$3\times3\times3$ cube. On every other orbit that they move, the six slices act by disjoint $4$-cycles. As before, $\Gamma_a$
contains a copy $\NN_a$ of $\NN$ that moves only $(a,a)$, and an even part that does not move $(a,a)$.

\begin{lemma}\label{lem:kappa}
On $V$ we have $L_d\ge\kappa(1-\Pi_d)$ with $\kappa=\frac3{14}$. If $d\ge2$, or if $d=1$ and the corner factor of $V$ is
one-dimensional, the same holds with $\kappa'=\frac5{22}$.
\end{lemma}
\begin{proof}
Each factor $V_o$ is moved by $\Gamma_d$ through $G_3$, or through $\Z_4^6$, or not at all. So the action of $\Gamma_d$ on $V$ extends to $G_3\times\Z_4^6$, and $V$ is a sum of representations $\rho\otimes\chi$, where $\rho$ is an irreducible representation of $G_3$
and $\chi$ a character of $\Z_4^6$. If $\dim\rho=1$, every slice acts by a scalar, and $L_d$ is $0$ or at least $1$.

Let $\dim\rho>1$. Then $\rho$ is nontrivial on $\CC\times\NN$. Nontrivial irreducible representations of $\CC=\Z_3^7\rtimes A_8$ have dimension at least $7$: this holds for $A_8$, and the orbits of $A_8$ on the nontrivial characters of $\Z_3^7$ have at least $8$ elements. In the same way those of
$\NN=\Z_2^{11}\rtimes A_{12}$ have dimension at least $11$. So $\dim\rho\ge7$.
Let $f$ be a unit vector and $A=ff^*\in\rho\otimes\rho^*$; the character $\chi$ cancels. The invariant part of $A$
has squared norm $1/\dim\rho\le\frac17$. By Theorem~\ref{thm:input}, $\langle L_dA,A\rangle\ge\frac12\cdot\frac67$. For $g\in\Gamma_d$
we have $\langle gAg^{-1},A\rangle=|\langle gf,f\rangle|^2$, and $1-\operatorname{Re}x\ge\frac12(1-|x|^2)$ for every complex $x$, so
\[
  \langle L_df,f\rangle\ge\tfrac12\langle L_dA,A\rangle\ge\tfrac3{14}.
\]
Under the additional assumptions $\CC$ acts trivially, so $\dim\rho\ge11$, and $\frac12\cdot\frac12\cdot\frac{10}{11}=\frac5{22}$.
\end{proof}

\subsection{Two projections}
\begin{lemma}\label{lem:two}
Let $\Pi,\Pi'$ be orthogonal projections with $\|\Pi\Pi'\|\le s\le1$, and let $M\ge\alpha(1-\Pi)$, $M'\ge\beta(1-\Pi')$ with
$\alpha,\beta\ge0$. Then
\[
  M+M'\ge\phi(\alpha,\beta,s^2):=\tfrac12\Bigl(\alpha+\beta-\sqrt{(\alpha+\beta)^2-4\alpha\beta(1-s^2)}\Bigr).
\]
For $\alpha=\beta$ this is $\alpha(1-s)$.
\end{lemma}
\begin{proof}
By the structure of pairs of projections it suffices to consider two lines in the plane at an angle with cosine at most $s$, where the bound is the
smaller eigenvalue of a $2\times2$ matrix.
\end{proof}

\subsection{Transversals}
Divide $24$ points into $12$ pairs, and let $\NN$ act on them as the group of even permutations of the pairs combined with an
even number of swaps inside pairs. This is how $\NN$ acts on the $24$ stickers of the middle edges and on wings, and how $\NN_a$ acts on $(a,a)$. A
\emph{transversal} is a set $R$ of $12$ points, one from each pair.

\begin{lemma}\label{lem:trans}
Let $\lambda\vdash24$ with $V_\lambda$ not one-dimensional, and let $u\in V_\lambda\otimes W$ be a unit vector invariant under $\NN$,
which may also act on $W$. Then $\|\Pi_{\Alt(R)}u\|^2\le\frac{13}{24}$, where $\Alt(R)$ acts on $V_\lambda$ only.
\end{lemma}
\begin{proof}
$\NN$ maps $R$ to every transversal $R'$ of the same parity, meaning that $|R'\setminus R|$ is even. Hence $\|\Pi_{\Alt(R)}u\|^2=\langle T'u,u\rangle$, where $T'$ is the average of
$\Pi_{\Alt(R')}$ over these $R'$. Let $T_b$ be the average of $\Pi_{\Alt(R')}$ over all $2^b$ transversals of $b$ pairs, and let $k$ be the number of cells
of $\lambda$ outside the first row. Tensoring with the sign does not change $\Pi_{\Alt(R)}$, so we may assume that there are at least
$k$ cells outside the first column.

For $w\in\{0,1\}^{12}$ let $\Phi_w$ be the projection onto the corresponding character of the group of swaps inside pairs, and
$e=(1,\dots,1)$. Then $T'=T_{12}+\sum_w\Phi_w\Pi_{\Alt(R)}\Phi_{w+e}$. By Pieri's rule $\Phi_w=0$ if $|w|>k$. So $T'=T_{12}$ for $k\le5$.

\emph{$k=1$.} In $\mathbb R^{24}=V_{(24)}\oplus V_{(23,1)}$ write a vector as $(x_i,y_i)_{i\le12}$, one pair of coordinates for each pair of points. Choose for each $i$ one of $x_i,y_i$ and call it $z_i$, and the other one $\bar z_i$. Then $\|\Pi_{\Alt(R')}v\|^2=\frac1{12}(\sum z_i)^2+\sum\bar z_i^2$.
If $\sum(x_i+y_i)=0$, the average over the $2^{12}$ choices is
\[
  \langle T_{12}v,v\rangle=\tfrac{13}{24}\|v\|^2-\tfrac1{48}\sum_i(x_i+y_i)^2\le\tfrac{13}{24}\|v\|^2 .
\]

\emph{$k=2$.} A computation gives $\|T_{12}\|<0.3$ for $(22,2)$ and $(22,1,1)$.

\emph{$k=3,4$.} A computation gives $\|T_b\|\le\frac12$ on $V_\lambda$, $\lambda\vdash2b$, for all $7\le b\le12$.

\emph{$k\ge5$.} Omit one pair. If $R_i$ is $R$ without its point in the pair $i$, then $\Alt(R_i)\subset\Alt(R)$ and
$\Pi_{\Alt(R)}\le\Pi_{\Alt(R_i)}$. Without the pair $i$ the parity condition is void, so $T'$ is at most the
average over $i$ of operators $T_{11}$ on the remaining $22$ points. In the same way $T_b$ is at most an average of operators
$T_{b-1}$. Each step removes two cells from the diagram, so at least three cells outside the first row and at least three outside the first
column are left. The descent ends in the case $k\in\{3,4\}$ above (up to transposition) or at $b=6$, where a computation gives
$\|T_6\|\le0.22$ for all $\lambda\vdash12$ with at least three cells outside the first row and at least three outside the first column.
\end{proof}

\begin{lemma}\label{lem:three4}
In the situation of Lemma~\ref{lem:trans}, let $R$ be the disjoint union of the supports of three $4$-cycles $e_1,e_2,e_3$. Let $Y_0$ be
the even part of $\langle e_1,e_2,e_3\rangle\cong\Z_4^3$, $\psi$ a character of $Y_0$, and $\Pi^\psi$ the projection onto its isotypic part. Then
$\langle\Pi^\psi u,u\rangle\le\frac58$.
\end{lemma}
\begin{proof}
Average $\Pi^\psi$ over conjugation by the elements of $\NN$ that preserve $R$; on $R$ they induce all of $\Alt(R)$. The result is a scalar
on each isotypic component of $\Alt(R)$, namely the multiplicity of $\psi$ divided by the dimension. Its maximum over all nontrivial
irreducible representations of $A_{12}$ and all $\psi$ is $\frac2{11}$, attained at $(11,1)$. This is an exact computation over the $77$ partitions of $12$. It covers the representations of $A_{12}$ that come from self-conjugate partitions, because no element of $Y_0$ has a cycle type with distinct odd parts:
so the two halves of $V_\mu$ have the same character on $Y_0$. With
$p=\|\Pi_{\Alt(R)}u\|^2\le\frac{13}{24}$ we get
$\langle\Pi^\psi u,u\rangle\le p+\frac2{11}(1-p)\le1-\frac9{11}\cdot\frac{11}{24}=\frac58$.
\end{proof}

\subsection{Two sets with disjoint complements}
\begin{lemma}\label{lem:kneser}
Let $U,U'\subset\{1,\dots,M\}$ have disjoint complements of size $r$, with $M-2r\ge2$. Then $\Pi_{\Alt(U)}\Pi_{\Alt(U')}=0$ on $V_\mu$, $\mu\vdash M$, unless $\mu$ or its transpose is $(M-k,k)$ with $k\le r$, and there the norm of the product is
$|\theta_k|$, $\theta_k=(-1)^k\binom rk/\binom{M-r}k$.

If $U_1,\dots,U_q$ are sets of this kind with pairwise disjoint complements, then on every $V_\mu$ that is not one-dimensional $\|\sum_i\Pi_{\Alt(U_i)}\|\le\max\bigl\{1,\,1+\max_{1\le k\le r}\max((q-1)\theta_k,-\theta_k)\bigr\}$.
\end{lemma}
\begin{proof}
The invariants of $\Alt(U)$ are the sum of those of $\Sym(U)$ and of the vectors on which $\Sym(U)$ acts by the sign. A transposition of two common points of $U$ and $U'$ acts as $1$ on vectors of the first kind and as $-1$ on those of the second kind, so mixed products vanish. By tensoring with the sign
it suffices to consider $\Sym(U)$ and $\Sym(U')$. Let $B,B'$ be the complements. As $B\subset U'$, and $\Sym(B)$ commutes with $\Sym(U)$, and likewise for $B'$,
\[
  \Pi_{\Sym(U)}\Pi_{\Sym(U')}=\Pi_{\Sym(U)\times\Sym(B)}\Pi_{\Sym(U')\times\Sym(B')} .
\]
The right side lives in the space of functions on $r$-subsets, which is the sum of the $V_{(M-k,k)}$, $k\le r$, each once. There both projections have rank one, and their product is given by the normalized eigenvalue $\theta_k$ of the Kneser graph of disjoint $r$-sets.

For several sets write $\Pi_{\Sym(U_i)}=P_i+P_i'$ with $P_i=\Pi_{\Sym(U_i)\times\Sym(B_i)}$. By the formula above $\Pi_{\Sym(U_i)}\Pi_{\Sym(U_j)}=P_iP_j$ for $i\ne j$, hence $P_i'P_j=P_i'P_j'=0$. So $\sum\Pi_{\Sym(U_i)}$ is the orthogonal sum of $\sum P_i$ and the projections $P_i'$. On $V_{(M-k,k)}$ the nonzero eigenvalues
of $\sum P_i$ are those of the $q\times q$ matrix with $1$ on the diagonal and $\theta_k$ elsewhere, $1+(q-1)\theta_k$ and $1-\theta_k$.
\end{proof}

\subsection{One orbit of centres}
Let $a\ne b$ be two depths. Under the slices of depths $a$ and $b$ the orbit $(a,b)$ becomes the following set of $24$ points: the pairs $(s,t)$, $s$ a slice
of depth $a$ and $t$ one of depth $b$, with different axes. Each of the $12$ slices acts as a $4$-cycle on the four points that contain
it. The same holds for $(a,0)$ and the slices of depths $1$ and $a$.

\begin{lemma}\label{lem:centre}
Let $V_\lambda$, $\lambda\vdash24$, be not one-dimensional, and let each of the $12$ slices act on $V_\lambda$ by its $4$-cycle times a scalar $\chi(s)$ with
$\chi(s)^4=1$. Then $\sum_s(1-E_s)\ge\ell=0.0986$.
\end{lemma}
\begin{proof}
\emph{Not all $\chi(s)$ equal, or all equal to $i$, or all to $-i$.} Each slice meets four slices of the other depth, so
$\sum_s(1-E_s)=\frac14\sum_{(s,t)}\bigl[(1-E_s)+(1-E_t)\bigr]$ over the $24$ pairs. The supports of $s$ and $t$ have one common point, so $s$ and $t$ act on $7$ points. If $\chi(s)\ne\chi(t)$, or
$\chi(s)=\chi(t)=\pm i$, the bracket is at least $0.0986$ on every representation of $S_7$ (computation). The bipartite graph of slices has edge
connectivity $4$, so if $\chi$ is not constant, there are at least four pairs with $\chi(s)\ne\chi(t)$. If $\chi$ is constant and equal to $\pm i$, all $24$ pairs count.

\emph{All $\chi(s)=1$, or all $-1$.} Tensoring with the sign exchanges the two cases, so let $\chi=1$. For an ordered pair $(p,q)$ of different axes let $S(p,q)$ be the union of the supports of the two slices
of depth $a$ with axis $p$ and the two of depth $b$ with axis $q$; it has $12$ points. Each slice belongs to two of these six sets. On every representation of $S_{12}$ that is not one-dimensional,
the sum of $1-E_s$ over the four slices is at least $0.29288$ (computation). Therefore
\[
  \sum_s(1-E_s)\ge\tfrac12\cdot0.29288\sum_{(p,q)}\bigl(1-\Pi_{\Alt(S(p,q))}\bigr).
\]
The $24$ points fall into six blocks of four according to the axes of $(s,t)$, and, in a suitable cyclic order of the blocks, the sets
$S_1,\dots,S_6$ are the arcs of three consecutive blocks. The sets $S_i$ and $S_{i+2}$ have $4$ common points, and their union $U_i$ consists of all points but one block; $\Alt(S_i)$ and $\Alt(S_{i+2})$ generate $\Alt(U_i)$.
By Lemma~\ref{lem:kneser} with $M=20$, $r=8$, the product of $\Pi_{\Alt(S_i)}$ and $\Pi_{\Alt(S_{i+2})}$ has norm at most $\max_{k\ge1}|\theta_k|=\frac23$ on the complement of the $\Alt(U_i)$-invariants. By the same lemma with $M=24$, $r=4$, $q=6$,
$\|\sum_i\Pi_{\Alt(U_i)}\|\le\frac65$. Hence, by Lemma~\ref{lem:two},
\[
  \sum_i(1-\Pi_{\Alt(S_i)})=\tfrac12\sum_i\bigl[(1-\Pi_{\Alt(S_i)})+(1-\Pi_{\Alt(S_{i+2})})\bigr]
  \ge\tfrac12\cdot\tfrac13\sum_i(1-\Pi_{\Alt(U_i)})\ge\tfrac16\bigl(6-\tfrac65\bigr)=0.8 .
\]
Altogether $\sum_s(1-E_s)\ge\frac12\cdot0.29288\cdot0.8>0.117$.
\end{proof}

\section{The $n\times n\times n$ cube: the six cases}\label{app:cases}

By Corollary~\ref{cor:transfer} and \eqref{eq:norm}, Theorem~\ref{thm:alln} follows from $m(n)\ge\frac1{14}$. Let $V=\bigotimes V_o$, with some $V_o$ not one-dimensional. Each case assumes that the previous ones do
not apply. Recall $\kappa=\frac3{14}$ and $\kappa'=\frac5{22}$.

In cases B, C and D we use the even part $Y$ of a group $\Z_4^3$ of rotations, which moves one orbit $o$ by three $4$-cycles and also rotates other
centres. Decompose the remaining factor $W$ of $V$ by the characters of $Y$. The group $\NN$ (or $\NN_a$) by which we average does not move these centres, so Lemma~\ref{lem:three4} applies to
each character $\psi$ separately.

\smallskip
\textbf{A. The corner factor is not one-dimensional; or the middle-edge factor is not, while all wing factors are.} Then $\CC$, or $\NN$, has no invariant vectors in $V$. So $\Pi_1=0$ and
$L\ge L_1\ge\kappa=0.2142\ldots$

\smallskip
From now on the corner factor is one-dimensional, and Lemma~\ref{lem:kappa} holds with $\kappa'$ for every depth.

\smallskip
\textbf{B. For some $a$ both $V_{(1,a)}$ and $V_{(a,a)}$ are not one-dimensional.} Let $u$ be a unit vector with $\Pi_1u=u$. The group $\Gamma_a$ contains $\NN_a$, which moves only $(a,a)$,
and the even part, which does not move $(a,a)$. Let $Y$ consist of the elements of the even part that involve only the three slices $x,y,z=+a$. Then $\Pi_a\le\Pi_Y\Pi_{\NN_a}$, and the two projections commute. On the wings $(1,a)$ these
slices are three $4$-cycles whose supports form a transversal. The vector $u$ is invariant under $\NN$. Since $\NN$ and $\NN_a$ commute, $u'=\Pi_{\NN_a}u$ is also invariant under $\NN$, and Lemma~\ref{lem:three4} gives $\|\Pi_Yu'\|^2\le\frac58\|u'\|^2$. So $\|\Pi_au\|^2\le\|\Pi_Yu'\|^2\le\frac58\|\Pi_{\NN_a}u\|^2$.

The vector $u$ is also invariant under the
even part $Y_1$ of the rotations of three outer slices that meet at a corner, and these move the centres $(a,a)$ by three $4$-cycles on a transversal. Lemma~\ref{lem:three4}, applied to unit vectors invariant under $\NN_a$, gives $\|\Pi_{\NN_a}\Pi_{Y_1}\|^2=\|\Pi_{Y_1}\Pi_{\NN_a}\|^2\le\frac58$. So $\|\Pi_{\NN_a}u\|^2\le\frac58$. Hence $\|\Pi_1\Pi_a\|\le\frac58$, and
$L\ge L_1+L_a\ge\kappa'(1-\frac58)=0.0852\ldots$

\smallskip
\textbf{C. For some $a$ the factor $V_{(1,a)}$ is not one-dimensional.} Now $V_{(a,a)}$ is one-dimensional, so the slices of depth $a$ commute on $V$, and $L_a\ge1-\Pi_a$. As in case B, $\|\Pi_a\Pi_1\|^2\le\frac58$. By
Lemma~\ref{lem:two}, $L\ge\phi(\kappa',1,\frac58)=0.0738\ldots$

\smallskip
From now on the factors of corners, middle edges and wings are one-dimensional. So the outer slices commute on $V$ and $L_1\ge1-\Pi_1$.

\smallskip
\textbf{D. For some $d$ the factor $V_{(d,d)}$ is not one-dimensional.} Here $\Pi_d\le\Pi_{\NN_d}$, and $\Pi_1\le\Pi_{Y_1}$ with $Y_1$ as in case B. Its $12$ centres of
type $(d,d)$ form a transversal. As in case C, $L\ge L_d+L_1\ge\phi(\kappa',1,\frac58)=0.0738\ldots$

\smallskip
\textbf{E. For some $a\ne b$, both at least $2$, the factor $V_{(a,b)}$ is not one-dimensional.} All $V_{(d,d)}$ are one-dimensional. Under the slices of depths $a$ and $b$ the orbits $(a,b)$ and $(b,a)$
are isomorphic, and the isomorphism is unique. Decompose $V_{(a,b)}\otimes V_{(b,a)}=\bigoplus\nu$ over this common action of $S_{24}$. Every other factor is one-dimensional or is moved by only one of the two depths, by commuting $4$-cycles, so it contributes only characters. By Lemma~\ref{lem:centre}, $L_a+L_b\ge\ell$ on
the components $\nu$ that are not one-dimensional; on the others $L_a+L_b$ is $0$ or at least $1$. So
\[
  L_a+L_b\ge\ell(1-\Pi_{ab}),
\]
where $\Pi_{ab}$ projects onto the vectors invariant under the slices of both depths. Such vectors exist only if $V_{(b,a)}$ is isomorphic to $V_{(a,b)}$ or to its product with the sign. Then they have the form $u=\sum_iv_i\otimes w_i$ with
$w_i\in W$, where $v_1$ is the canonical invariant vector of $V_{(a,b)}\otimes V_{(b,a)}$, and $v_2$ the canonical vector that changes by the sign; $v_1$ exists in the first case, $v_2$ in the second one, and both if $V_{(a,b)}$ is isomorphic to its product with the sign.

Let $Z_0$ be the even part of the group $\Z_4^6$ of rotations of the six faces; then $\Pi_1\le\Pi_{Z_0}$. Let $x\in Z_0$ act on the two orbits by the permutations $\sigma_1(x)$ and $\sigma_2(x)$ of the $24$ points, and put $\hat x=\sigma_1(x)^{-1}\sigma_2(x)$. Then
$\langle xv_1,v_1\rangle=\tilde\chi(\hat x)$, where $\tilde\chi$ is the normalized character of $V_{(a,b)}$. For $v_2$ there is an additional factor $\sgn\sigma_1(x)$, which is $1$: a quarter turn of a face is one $4$-cycle on each orbit, and $x$ consists of an even number of them. The mixed terms $\langle xv_1,v_2\rangle$ vanish, because the
class of $\hat x$ does not split in $A_{24}$.
The isomorphism takes a face to the opposite one and reverses the sense of rotation, as seen from outside the cube. So $\hat x$ rotates opposite faces by the same angle,
and $x\mapsto\hat x$ is a homomorphism of $Z_0$ onto $Z_1=\{y\in\Z_4^3:\sum y_i\text{ even}\}$.

The group $Z_0$ acts on $W$ by commuting unitary operators, so $x\mapsto\sum_i\langle xw_i,w_i\rangle$ is positive definite, that is, a convex combination of characters $\psi$ of $Z_0$ if $\|u\|=1$. Therefore
\[
  \langle\Pi_{Z_0}u,u\rangle\le\max_\psi\frac1{|Z_0|}\sum_{x\in Z_0}\tilde\chi(\hat x)\psi(x).
\]
The average is zero if $\psi$ does not factor through $x\mapsto\hat x$; otherwise it is the multiplicity of a character of $Z_1$ in $V_{(a,b)}$ divided by the dimension. An exact computation over the $1{,}573$ partitions of $24$ other than
$(24)$ and $(1^{24})$ shows that the maximum is $\frac5{23}$, attained at $(23,1)$. So $\|\Pi_1\Pi_{ab}\|^2\le\frac5{23}$ and $L\ge\phi(\ell,1,\frac5{23})=0.0754\ldots$

\smallskip
\textbf{F. Only factors $V_{(a,0)}$ are not one-dimensional.} Take one of them. The other factors of this kind are moved by the slices of depth $1$ only, among those of depths $1$ and $a$, and contribute characters. By Lemma~\ref{lem:centre}, $L\ge L_1+L_a\ge\ell=0.0986$.

\smallskip
The smallest of these bounds is $0.0738\ldots>\frac1{14}=0.0714\ldots$\qed

\section{Computations used for Theorem~\ref{thm:alln}}\label{app:comp}

Table~\ref{tab:comp} lists them. ``Cholesky'' means that the difference between the threshold and the operator, with the sign that makes it positive, was factored in Young's orthogonal form in double precision, with an explicit bound for all rounding
errors \cite{Higham02}; the last column gives this bound, which is far smaller than the margin in every case. Since $T_b=\sum_w\Phi_w\Pi_{\Alt(R)}\Phi_w$, with $\Phi_w$ as in the proof of Lemma~\ref{lem:trans}, the norm of $T_b$ is the largest norm of a compression $\Pi_{\Alt(R)}\Phi_w\Pi_{\Alt(R)}$. These compressions, on the vectors invariant under $\Alt(R)$, are the matrices that are factored; they are small. The largest matrices, of order $7{,}700$, belong to the four slices on $S_{12}$.

\begin{table}[h]
\centering
\begin{tabular}{lll}
\toprule
Statement & Where & Method, error bound\\
\midrule
Theorem~\ref{thm:input} & throughout & \cite{Qu26}, \cite{Pod27}\\
maximum $2/11$, $77$ partitions of $12$ & Lemma~\ref{lem:three4} & exact\\
maximum $5/23$, $1{,}573$ partitions of $24$ & case E & exact\\
$\|T_{12}\|<0.3$ for $(22,2)$ and $(22,1,1)$ & Lemma~\ref{lem:trans} & Cholesky, $5\cdot10^{-12}$\\
$\|T_b\|\le\frac12$, $k=3,4$, $7\le b\le12$, $48$ diagrams & Lemma~\ref{lem:trans} & Cholesky, $9\cdot10^{-9}$\\
$\|T_6\|\le0.22$, $69$ diagrams & Lemma~\ref{lem:trans} & Cholesky, $10^{-12}$\\
pairs of $4$-cycles $\ge0.0986$, $210$ cases on $S_7$ & Lemma~\ref{lem:centre} & Cholesky, $2\cdot10^{-12}$\\
four slices $\ge0.29288$, $75$ diagrams of $S_{12}$ & Lemma~\ref{lem:centre} & Cholesky, $2\cdot10^{-8}$\\
edge connectivity $4$; isomorphisms of orbits & Appendices~\ref{app:lemmas}, \ref{app:cases} & enumeration\\
\bottomrule
\end{tabular}
\medskip
\caption{Computations used for Theorem~\ref{thm:alln}.}\label{tab:comp}
\end{table}

\end{document}